\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\DeclareMathOperator{\rad}{rad}

\newcommand{\wt}{\operatorname{wt}}

\title[Primitive solutions of $m\sigma(m)=n\sigma(n)$]{Primitive solutions of $m\,\sigma(m)=n\,\sigma(n)$:\\ counting and small supports}
\author{Vamshi Jandhyala}
\date{25 December 2026. Preprint v1; not peer reviewed}
\subjclass[2020]{11A25, 11N25, 11D72}
\keywords{sum of divisors, primitive solutions, Guy's problem B11, Moser, Mersenne primes}

\begin{document}

\begin{abstract}
Leo Moser asked whether the equation $m\sigma(m)=n\sigma(n)$ has infinitely many primitive solutions, and Guy asked whether $m/n$ is bounded on its solutions (problem B11 in Guy's \emph{Unsolved Problems in Number Theory}). Both questions remain open. We prove that there are at most $N^{4/17+o(1)}$ primitive solutions with $\max(m,n)\le N$. We also prove that the number of ordered solutions with first entry at most $X$ is $\kappa X+O(X^{4/17+\varepsilon})$ with $\kappa>0$, and the number of pairs $m<n\le X$ is $\kappa'X+O(X^{4/17+\varepsilon})$ with another constant $\kappa'>0$. Guy attributes an asymptotic of the form $cx$ to Erd\H{o}s, but the cited paper proves it for the different equation $\sigma(m)/m=\sigma(n)/n$. Infinitely many primitive solutions exist if and only if the mean square of the error term in the first count tends to infinity. On small supports we show that no solution has at most two prime factors in $mn$. When $mn$ has exactly three prime factors we prove a structure theorem, and we prove that every solution of a further three-prime shape is one of the conditional Mersenne solutions. Most of the small-support results are formalised in Lean.
\end{abstract}

\maketitle

\section{Introduction}

Write $\sigma(n)$ for the sum of the positive divisors of $n$ and put $A(n)=n\sigma(n)$. Moser observed that $A$ is not injective: $A(12)=12\cdot28=336=14\cdot24=A(14)$. Since $\sigma$ is multiplicative, every solution of $A(m)=A(n)$ produces infinitely many: if $t$ is coprime to $mn$ then $A(tm)=A(tn)$. Moser therefore asked for primitive solutions, those for which no common divisor $d>1$ leaves a solution $(m/d,n/d)$, and asked whether there are infinitely many \cite[B11]{guy}. Guy adds a second question: if $A(m)=A(n)$, is $m/n$ bounded?

One conditional construction of primitive solutions is known. For distinct Mersenne primes $2^a-1$ and $2^b-1$,
\[
x=2^{a-1}(2^b-1),\qquad y=2^{b-1}(2^a-1)
\]
is a primitive solution, and $(12,14)$ is the case $\{a,b\}=\{2,3\}$. Schott's OEIS entry A337875 (2020) records this family and its primitivity, and A337876 lists the pairs \cite{oeis}. Noppakaew and Pongsriiam \cite[Example~7]{np} prove primitivity again in 2023 and note that this ``is only a conditional solution to Moser's problem''; their Question~33(i) repeats Guy's ratio question.

\subsection*{An attribution}
Guy's entry for B11 states that Erd\H{o}s ``proved that the number of solutions of $m\sigma(m)=n\sigma(n)$ with $m<n<x$ is $cx+o(x)$'', citing \cite{erdos}. Noppakaew and Pongsriiam repeat the statement. The cited paper treats a different equation. Its Theorem~2 is the asymptotic $c_2x+o(x)$ for the number of solutions of $\sigma(a)/a=\sigma(b)/b$ with $a<b\le x$, and its proof is a sketch. Erd\H{o}s calls a pair primitive when no prime divides both entries to the same exponent; for our equation this is the notion of a \emph{core} below, which is weaker than Moser's primitivity. Erd\H{o}s's method plausibly adapts, but we found no published proof for $m\sigma(m)=n\sigma(n)$. Corollary~\ref{cor:guy} below supplies one, with a power saving in the error term.

For the equation $\sigma(a)/a=\sigma(b)/b$, Pollack and Pomerance \cite[Theorem~1.5]{pp} proved that the number of primitive (``primitive friendly'') pairs in $[1,x]$ is at most $x^{1/2+o(1)}$. Theorem~\ref{thm:primitive} is the analogue for $A$. Its proof is different: we build a directed divisibility graph on the primes of a pair, recover the pair from one prime in each source component, and bound the possible source minima by an analysis of short cycles and norm equations.

\subsection*{Results}
A solution is an ordered pair $(x,y)$ of distinct positive integers with $A(x)=A(y)$. Call it a \emph{core} if no prime divides $x$ and $y$ to the same positive exponent. Every primitive solution is a core, since an equal prime power could be divided out by multiplicativity; Proposition~\ref{prop:ess} shows that the two notions give the same answer to Moser's question.

\begin{theorem}\label{thm:primitive}
The number of cores $(x,y)$ with $x<y\le N$ is at most $N^{4/17+o(1)}$ as $N\to\infty$. The number of integers $n\le N$ that belong to some core, with no restriction on the partner, is also at most $N^{4/17+o(1)}$.
\end{theorem}

Since $4/17<1/2$, the sum of $1/y$ over cores converges, and the integers belonging to cores have density zero. Members of all solutions have positive lower density, since $(12t,14t)$ is a solution for every $t$ coprime to $42$; Corollary~\ref{cor:density} shows that their natural density exists.

Let $f(n)$ be the number of $m\ne n$ with $A(m)=A(n)$ and put $C(X)=\sum_{n\le X}f(n)$. The value $f(n)$ is finite because $m^2\le A(m)=A(n)$.

\begin{theorem}\label{thm:count}
There is a constant $\kappa>0$ such that $C(X)=\kappa X+O_\varepsilon(X^{4/17+\varepsilon})$ for every $\varepsilon>0$. If there are finitely many primitive solutions, then $f$ is periodic, $\kappa$ is rational and $C(X)-\kappa X$ is bounded. If there are infinitely many, then
\[
\lim_{X\to\infty}\frac1X\sum_{n\le X}\bigl(C(n)-\kappa n\bigr)^2=+\infty,
\]
and the power series $\sum f(n)z^n$ has the unit circle as a natural boundary.
\end{theorem}

Guy's count runs over pairs $m<n<x$ rather than over ordered pairs with the first entry bounded. The same method gives it.

\begin{corollary}\label{cor:guy}
The number of solutions $(m,n)$ with $m<n\le X$ is $\kappa'X+O_\varepsilon(X^{4/17+\varepsilon})$, where
\[
\kappa'=\sum_{\substack{(u,v)\text{ core}\\u<v}}\frac1v\prod_{p\mid uv}\Bigl(1-\frac1p\Bigr)>0 .
\]
\end{corollary}

The dichotomy uses Proposition~\ref{prop:ess}, which rests on the theorem of Evertse, Schlickewei and Schmidt on unit equations \cite{ess}. The asymptotic itself uses only Theorem~\ref{thm:primitive}.

The remaining results concern solutions on few primes. They need neither primitivity nor any size condition, and most of them are formalised in Lean (Section~\ref{sec:lean}).

\begin{theorem}\label{thm:two}
No solution has $\omega(xy)\le2$. Equivalently, for distinct primes $p,q$ the map $(a,b)\mapsto A(p^aq^b)$ is injective.
\end{theorem}

The pair $(12,14)$ shows that three primes are possible. Theorem~\ref{thm:three} gives the shape of every three-prime solution, and Theorem~\ref{thm:mersenne} classifies one family of shapes completely.

\begin{theorem}\label{thm:mersenne}
Let $p,q,s$ be distinct primes, $u,\alpha,\gamma\ge1$, and suppose
\[
A\bigl(p^{u-1+\alpha}q\bigr)=A\bigl(p^{u-1}s^{\gamma}\bigr).
\]
If $s>q$ or $\gamma\le2$, then $p=2$, $\gamma=1$, $q=2^u-1$ and $s=2^{u+\alpha}-1$.
\end{theorem}

For the ratio question, the elementary bound $(y/x)^2\le2^{\omega(x)}$ for $x<y$ (Lemma~\ref{lem:ratio}) shows that unbounded ratios need unboundedly many primes in the smaller entry. Section~\ref{sec:comp} reports computations: there are $46$ primitive solutions with $\max(x,y)\le1{,}500{,}000$, and a primitive solution with ratio $y/x>2.3623$.

\section{Preliminaries}

For coprime $a,b$ the divisors of $ab$ are the products of divisors of $a$ and of $b$, so $\sigma$, $A$ and $I(n)=\sigma(n)/n$ are multiplicative. For a prime $p$ and $e\ge0$ put $F_e(z)=1+z+\dots+z^e$, so $\sigma(p^e)=F_e(p)$. Note $F_e(p)\equiv1\pmod p$, and $A(p^e)$ is strictly increasing in $e$.

\begin{lemma}[cores]\label{lem:core}
Every solution can be written uniquely as $(ut,vt)$ with $(u,v)$ a core and $\gcd(t,uv)=1$. A primitive solution is a core.
\end{lemma}

\begin{proof}
Let $t$ be the product of the prime powers $p^e$ with $p^e\parallel x$ and $p^e\parallel y$, $e\ge1$. Then $t$ is coprime to $u=x/t$ and $v=y/t$, so $A(x)=A(t)A(u)$ and $A(y)=A(t)A(v)$, and $A(u)=A(v)$. No prime has equal positive exponents in $u$ and $v$, and $u\ne v$. Conversely, if $(ut,vt)$ is a solution with these properties, the prime powers of $t$ are exactly those dividing $x$ and $y$ to the same exponent, so $t$ is determined. The last sentence is the case $t=1$.
\end{proof}

\begin{proposition}\label{prop:ess}
For a finite set $S$ of primes there are finitely many cores supported on $S$. Consequently there are infinitely many primitive solutions if and only if there are infinitely many cores.
\end{proposition}

\begin{proof}
We use the theorem of Evertse, Schlickewei and Schmidt \cite[Theorem~1.1]{ess} in the following special case. Let $U_S$ be the group of nonzero rationals whose numerator and denominator are supported on $S$. For fixed nonzero rationals $c_1,\dots,c_n$ the equation $c_1z_1+\dots+c_nz_n=1$ has finitely many solutions $z_i\in U_S$ with no vanishing subsum; the number is bounded in terms of $n$ and $|S|$ alone.

Let $(x,y)$ be a core supported on $S=\{p_1,\dots,p_s\}$ and write $a_p=v_p(x)$, $b_p=v_p(y)$, allowing zero. Multiplying $A(x)=A(y)$ by $\prod_{p\in S}(p-1)$ gives
\[
\prod_{p\in S}\bigl(p^{2a_p+1}-p^{a_p}\bigr)-\prod_{p\in S}\bigl(p^{2b_p+1}-p^{b_p}\bigr)=0.
\]
Expanding, this is a vanishing sum of $2^{s+1}$ signed $S$-units. Partition the terms into minimal vanishing subsums and record the partition and the ratios of the terms in each block to one fixed term of that block. By the theorem quoted, the number of possible records is bounded in terms of $s$.

We show that a record determines the core. Suppose two cores $(x,y)$ and $(x',y')$ share a record, fix $p\in S$, and let $d=a'_p-a_p$, $f=b'_p-b_p$. Since the within-block ratios agree, the change in $p$-adic valuation from the first expansion to the second is constant on each block. So in the first expansion the terms with a given change form a union of blocks and sum to zero. On the $x$ side the possible changes are $d$ and $2d$ (the two choices $p^{2a_p+1}$ and $p^{a_p}$ in the factor at $p$). If $d\ne0$, each of these two groups has nonzero sum, because fixing the choice at $p$ leaves a signed power of $p$ times $\prod_{r\ne p}(r^{2a_r+1}-r^{a_r})\ne0$. If $d=0$ the single group is the whole product, again nonzero. The same holds on the $y$ side. Hence $\{d,2d\}=\{f,2f\}$, so $d=f$. If $d\ne0$, the groups of each choice at $p$ cancel across the two sides, giving $p^{a_p}P=p^{b_p}Q$ and $p^{2a_p+1}P=p^{2b_p+1}Q$ with $P,Q$ the products over $r\ne p$; dividing gives $a_p=b_p$, and then $a'_p=b'_p$. In a core equal exponents are zero, so $d=a'_p-a_p=0$, a contradiction. Thus $d=f=0$ at every $p$, and the cores coincide.

For the consequence: every primitive solution is a core. Conversely, dividing a solution repeatedly by a common divisor that preserves the equation ends at a primitive solution with the same reduced ratio $x/y$. The prime support of a core equals the support of its reduced ratio, since every prime has different exponents. If there were finitely many primitive solutions, there would be finitely many reduced ratios, hence a finite set $S$ containing the support of every core, and finitely many cores.
\end{proof}

\begin{lemma}\label{lem:ratio}
If $A(x)=A(y)$ and $x<y$, then $(y/x)^2=I(x)/I(y)<2^{\omega(x)}$.
\end{lemma}

\begin{proof}
$x^2I(x)=A(x)=A(y)=y^2I(y)$ gives the identity. For $p^e\parallel x$, $I(p^e)<p/(p-1)\le2$, so $I(x)<2^{\omega(x)}$, and $I(y)\ge1$.
\end{proof}

\section{Counting cores}\label{sec:count}

Throughout this section $(x,y)$ is a core with $x<y\le N$. Put $L=\log N$ and $z=\sqrt L$, with $N$ large. For a prime $p\mid xy$ write $a_p=v_p(x)$, $b_p=v_p(y)$, $w_p=a_p+b_p$. Since $(x,y)$ is a core, $a_p\ne b_p$; call $p$ \emph{positive} if $a_p>b_p$ and \emph{negative} otherwise, and \emph{shared} if $a_p,b_p\ge1$.

\subsection{The divisibility graph}
The \emph{graph} of $(x,y)$ has the primes of $xy$ as vertices, with an edge $q\to p$ when $p\mid F_{b_q}(q)$ and $p$ is positive, or $p\mid F_{a_q}(q)$ and $p$ is negative. There are no loops, because $F_e(p)\equiv1\pmod p$. Graphs of this kind, and the analysis of their short cycles, are standard in the study of odd perfect numbers \cite{zel,bvz}.

Every vertex has an incoming edge. For positive $p$, comparing $p$-adic valuations in $x\sigma(x)=y\sigma(y)$ gives $v_p(\sigma(y))=a_p-b_p+v_p(\sigma(x))\ge1$, and $\sigma(y)=\prod_qF_{b_q}(q)$, so $p\mid F_{b_q}(q)$ for some $q$; similarly for negative $p$. Partition the vertices into classes of mutual reachability. A \emph{source} is a class with no incoming edge from outside it. Contracting classes gives an acyclic graph, so every vertex is reachable from some source, and each source contains a directed cycle and has at least two vertices. For a source $C$ let $x_C,y_C$ be the parts of $x,y$ supported on $C$, and put
\[
\wt(C)=x_Cy_C,\qquad m(C)=\sum_{p\in C}w_p,\qquad t(C)=\min C.
\]
For positive $p\in C$ every factor $F_{b_q}(q)$ divisible by $p$ comes from an edge $q\to p$, so $q\in C$, and
\begin{equation}\label{eq:sourcediv}
p^{a_p-b_p}\mid\sigma(y_C)\quad(p\in C\text{ positive}),\qquad p^{b_p-a_p}\mid\sigma(x_C)\quad(p\in C\text{ negative}).
\end{equation}
If $C$ has no shared prime, \eqref{eq:sourcediv} says $x_C\mid\sigma(y_C)$ and $y_C\mid\sigma(x_C)$. Both are larger than $1$, so $\sigma(x_C)\sigma(y_C)/(x_Cy_C)$ is an integer at least $2$, while each prime power contributes at most $1+1/(p-1)$ to it. Hence
\begin{equation}\label{eq:unshared}
2\le\exp\bigl(m(C)/(t(C)-1)\bigr)\quad\text{if $C$ has no shared prime.}
\end{equation}
In particular a source with $m(C)\le8$ and $t(C)$ large has a shared prime.

\subsection{Recovering a pair}

\begin{lemma}\label{lem:recover}
Let $T$ be a finite set of primes. The number of cores $(x,y)$ with $x<y\le N$ such that every prime of $T$ divides $xy$ and $T$ contains a vertex of every source is at most $\exp(O(L/\log L))$, uniformly in $T$.
\end{lemma}

\begin{proof}
We encode $(x,y)$ by a bit string from which it can be decoded given $T$. First record the pair $(a_p,b_p)$ at every prime $p\le z$, zeros allowed; this costs $O(z\log L)=O(L/\log L)$ bits since each exponent is at most $L/\log2$. Then explore the graph: start with all primes $p\le z$ dividing $xy$ and all primes of $T$, which divide $xy$ by hypothesis, and repeatedly process the least discovered but unprocessed vertex. On processing a vertex $q>z$, read its two exponents in unary. At each processed vertex $q$, list the distinct prime factors above $z$ of $F_{a_q}(q)F_{b_q}(q)$ in increasing order and read one bit per factor saying whether it divides $xy$, adding those that do. Every edge out of a processed vertex is examined, every class is strongly connected, and every vertex is reachable from a source, so the exploration finds every vertex and its exponents.

The unary exponents cost $\sum_{p>z}(w_p+2)=O(L/\log z)$ bits, as there are $O(L/\log z)$ primes above $z$ in $xy$. The factor bits number at most $\sum_q\log(F_{a_q}(q)F_{b_q}(q))/\log z\le\log(\sigma(x)\sigma(y))/\log z=O(L/\log L)$, since $\sigma(n)\le n^2$.
\end{proof}

So it suffices to count the possible sets of source minima. For a prime $t$, let $W_t$ be the least value of $\wt(C)$ over all sources $C$ with $t(C)=t$ of all cores, if there is one.

\begin{proposition}[local bound]\label{prop:local}
For $Z\ge2$, the number of primes $t$ with $W_t\le Z$ is at most $Z^{2/17+o(1)}$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:primitive}, assuming Proposition~\ref{prop:local}]
Fix $s>2/17$. By the proposition and dyadic grouping, $\Sigma_s=\sum_tW_t^{-s}<\infty$. Given a core, let $T$ be the set of minima of its sources; every prime of $T$ divides $xy$. The sources are disjoint, so $\prod_{t\in T}W_t\le\prod_C\wt(C)\le xy\le N^2$. The number of finite sets $T$ of primes with $\prod_{t\in T}W_t\le N^2$ is at most
\[
\sum_T\Bigl(\frac{N^2}{\prod_{t\in T}W_t}\Bigr)^s\le N^{2s}\prod_t\bigl(1+W_t^{-s}\bigr)\le N^{2s}e^{\Sigma_s}.
\]
With Lemma~\ref{lem:recover} the number of cores is at most $N^{2s+o(1)}$, and $s\downarrow2/17$ gives the first claim. For the second, if $n\le N$ belongs to a core with partner $r$, then $r^2\le A(r)=A(n)=n^2\sum_{d\mid n}1/d\le N^2(1+\log N)$, so both entries are at most $N^{1+o(1)}$; apply the first claim at that height.
\end{proof}

The rest of this section proves Proposition~\ref{prop:local}. Sources with $m(C)\ge9$ have $\wt(C)\ge t^9$, so they contribute at most $Z^{1/9}$ minima. From now on $C$ is a source with $m=m(C)\le8$, $t=t(C)$ and $W=\wt(C)\le Z$.

\subsection{Counting tools}
Fixed powers of $\log(2Z)$ are absorbed into $Z^{o(1)}$. A nonzero integer of absolute value $Z^{O(1)}$ has $Z^{o(1)}$ divisors, so it has $Z^{o(1)}$ ordered factorisations into a bounded number of factors.

\begin{lemma}\label{lem:onevertex}
Once one vertex of a source with $m\le8$ is given, there are $Z^{o(1)}$ possibilities for the source.
\end{lemma}

\begin{proof}
Guess the exponent pair of the given vertex. Mutual reachability gives an edge from a known vertex to an unknown one until the source is complete; the new prime divides a known geometric sum $F_e(q)$, of size $Z^{O(1)}$, so there are $Z^{o(1)}$ choices for it and $O(1)$ for its exponents. There are at most seven steps.
\end{proof}

So it is enough to count the possible values of any one vertex, which may depend on the case. We may discard bounded $t$, and sources with $W\ge t^{17/2}$, for which $t\le Z^{2/17}$. Henceforth
\begin{equation}\label{eq:range}
t\text{ is large},\qquad W<t^{17/2},
\end{equation}
and by \eqref{eq:unshared} the source has a shared vertex.

\begin{lemma}[norm equations]\label{lem:norm}
Let $D\ge1$ and $M\ne0$ be integers. The equation $U^2-DV^2=M$ has $Z^{o(1)}$ integer solutions with $|U|,|V|\le Z^{O(1)}$, uniformly for $D,|M|\le Z^{O(1)}$.
\end{lemma}

\begin{proof}
If $D$ is a square, factor $(U-\sqrt DV)(U+\sqrt DV)=M$ and use the divisor bound. Otherwise absorb the square part of $D$ into $V$, so that $D$ is squarefree. Divide $U,V$ by $g=\gcd(U,V)$; then $g^2\mid M$, leaving $u^2-Dv^2=M'$ with $\gcd(u,v)=1$. A prime dividing $v$ and $M'$ would divide $u$, so $v$ is invertible modulo $|M'|$ and $u/v$ is a square root of $D$ modulo $|M'|$. There are at most $4\cdot2^{\omega(|M'|)}$ such roots: one class modulo $p$ for $p\mid D$ (only exponent $1$ allows a root), two modulo $p^j$ for odd $p\nmid D$, and at most four modulo $2^j$. Within one class, the quotient of two values $u+v\sqrt D$ has integer coordinates and norm $1$, so it is $\pm1$ or has absolute value at least $2$ or at most $1/2$. The values have absolute value between $Z^{-O(1)}$ and $Z^{O(1)}$, so each class contains $O(\log(2Z))$ solutions.
\end{proof}

\begin{lemma}\label{lem:conic}
Let $g,f,T\ge1$ and $u,v\ge0$ be integers with $u^2<4g^2f$. The equation
\begin{equation}\label{eq:conic}
gX^2+fY^2-TXY+uX+vY+fg=0
\end{equation}
has $Z^{o(1)}$ positive integer solutions of size $Z^{O(1)}$, uniformly in parameters of size $Z^{O(1)}$.
\end{lemma}

\begin{proof}
A solution forces $T>2\sqrt{gf}$, by the square of $\sqrt gX-\sqrt fY$. Put $D=T^2-4gf$, $J=Tu+2gv$ and $K=u^2-4g^2f<0$. Completing squares,
\[
(DY-J)^2-D(2gX-TY+u)^2=J^2-DK>0,
\]
and the two bracketed quantities determine $X,Y$. Apply Lemma~\ref{lem:norm}.
\end{proof}

\subsection{Short cycles}
Label each edge $q\to p$ by a factor of the relevant $F_e(q)$ divisible by $p$: use $q+1$ for $e=1$, $q^2+q+1$ for $e=2$, $q+1$ or $q^2+1$ for $e=3$, and $F_e$ itself for $e\ge4$. Write $Q_c(z)=z^2+cz+1$ for $c\in\{0,1\}$, and call the label $z+1$ \emph{linear}. A linear edge strictly decreases the prime for primes above $3$, since an odd prime dividing $q+1$ is at most $(q+1)/2$. Cycles are simple.

\begin{lemma}[one nonlinear edge]\label{lem:onenonlinear}
Consider sources containing a cycle with exactly one nonlinear edge, in one of the cases (a) $m=8$; (b) $m=7$ and the nonlinear label is $Q_c$; (c) $m=6$, the cycle has three linear edges and exhausts the source, and the sender $p$ of the nonlinear edge has weight $3$. In each case these sources contribute at most $Z^{2/17+o(1)}$ minima.
\end{lemma}

\begin{proof}
Let the cycle start at $p$ with nonlinear label $F$ and return through $\ell\ge1$ linear edges. Reading backwards, $r_0=p$, $r_i=k_ir_{i-1}-1$ with $k_i\ge2$, and $r_\ell\mid F(p)$. With $K_i=k_1\cdots k_i$ we have $r_i=K_ip-B_i$, $B_0=0$, $B_i=k_iB_{i-1}+1$, and $0<B_i/K_i<1$, so $r_i\asymp K_ip$. Put $K=K_\ell$. For fixed $k_1,\dots,k_\ell$, $r_\ell$ divides the positive integer $K^{\deg F}F(B_\ell/K)$, which leaves $Z^{o(1)}$ choices of $p$.

In case (a), the last vertex gives $W\gg t^8K$, and $\min(t,K)^9\le t^8K$, so either $t$ or $K$ is $O(Z^{1/9})$; giving $K$ costs $Z^{o(1)}$ further choices by ordered factorisation.

In cases (b) and (c), $F=Q_c$ (in case (c) because $p$ has exponents at most $2$); put $h=F(p)/r_\ell$, so $Kh\asymp p$. For any $i$, one may instead give $h$ and all $k_j$ with $j\ne i$: then $r_\ell\equiv-D_i\pmod{r_{i-1}}$, where $D_i$ comes from $1$ by $d\mapsto k_jd+1$ for $j=i+1,\dots,\ell$, so $r_{i-1}$ divides the positive integer $K_{i-1}^2\bigl(Q_c(B_{i-1}/K_{i-1})+hD_i\bigr)$, fixing $p$ up to $Z^{o(1)}$ choices. Hence the cycle is encoded by $E$, the product of all of $k_1,\dots,k_\ell,h$ except a largest one.

In case (b), put $R=K_{\ell-1}$. Then $E^2\le(Rk_\ell)(Rh)\ll Rp$ and $\prod_iK_i\ge R^2$, so counting each cycle vertex once and the remaining multiplicity at least $t$,
\[
W\gg t^7(p/t)^{\ell+1}\prod_{i\le\ell}K_i\ge t^5p^2R^2\gg t^5E^4\ge\min(t,E)^9 .
\]
In case (c), $\ell=3$. The three products omitting $h,k_3,k_2$ are each at least $E$, so $E^3\le k_1^3k_2^2k_3^2h^2\ll k_1p^2$; all six units are on the cycle, so $W=p^3r_1r_2r_3\gg p^6k_1^3k_2^2k_3\gg E^9$. In cases (b) and (c) one of $t,E$ is $O(Z^{1/9})$, and $1/9<2/17$.
\end{proof}

\begin{lemma}[two quadratic edges]\label{lem:twoquad}
Sources containing a two-cycle with two quadratic labels contribute at most $Z^{o(1)}$ minima; a two-cycle with one linear and one quadratic label does not occur for large primes; and for $m=8$, sources containing a cycle with exactly two quadratic edges and all others linear contribute at most $Z^{2/17+o(1)}$ minima.
\end{lemma}

\begin{proof}
For $q\mid Q_c(p)$ and $p\mid Q_d(q)$, the number $T=(p^2+cp+q^2+dq+1)/(pq)$ is an integer. It is absolutely bounded: in a positive solution of $P^2+cP+R^2+dR+1=TPR$, replacing $P$ by $(R^2+dR+1)/P=TR-c-P$ preserves the equation. If $P>R\ge2$ then $P\ge R+2$, since $R^2+dR+1\equiv2-d\pmod{R+1}$, so the new value is less than $R$; equality $P=R>1$ is impossible modulo $P$. Descent reaches a coordinate $1$, and then the other divides $2+c$ or $2+d$. For $c=d$ this is the system $x\mid y^2+ay+1$, $y\mid x^2+ax+1$ solved by Mills \cite{mills53}, and Mills \cite{mills56} treats more general equations of this kind; compare \cite[Lemmas~4 and~5]{bvz}. What is new here is only the use of the bound on $T$ inside the weighted count. So there are finitely many $T$, and Lemma~\ref{lem:conic} with $f=g=1$, $u=c$, $v=d$ gives $Z^{o(1)}$ choices.

If $p\mid q+1$ and $q\mid Q_c(p)$ then $q\ge2p-1$, and $Q_c(p)/q\equiv-1\pmod p$ is positive but below $p-1$ for large $p$, a contradiction; for $c=1$ this is \cite[Lemma~1]{zel}.

For $m=8$, split the cycle at the two vertices $p,q$ sending the quadratic edges and reverse the two linear paths: $X=Ap-B$, $Y=Cq-D$ with $0\le B<A$, $0\le D<C$ (an empty path has $A=1$, $B=0$), $Y\mid Q_c(p)$ and $X\mid Q_d(q)$. Put $f=B^2+cAB+A^2$, $g=D^2+dCD+C^2$, $u=g(2B+cA)$, $v=f(2D+dC)$. Then $gX^2+fY^2+uX+vY+fg$ is divisible by $XY$: modulo $Y$ it is $gA^2Q_c(p)$ and modulo $X$ it is $fC^2Q_d(q)$. The quotient $T$ is positive with $T\ll AC\max(p/q,q/p)$, and $u^2-4g^2f=g^2A^2(c^2-4)<0$, so Lemma~\ref{lem:conic} applies once the ordered lists of multipliers $k_i$ along the two linear paths and $T$ are fixed. These lists determine $A,B,C,D$, and for given $A$ and $C$ there are $Z^{o(1)}$ of them, being ordered factorisations into at most eight factors. The weights at $p$ and $q$ are at least $2$, and each nonempty path has its own initial vertex, so $W\gg t^8AC(p/t)^2(q/t)^2$. For $t\in[t_0,2t_0)$ this gives $AC,T\ll Z/t_0^8$, and the count is at most $Z^{o(1)}\min\{t_0,(Z/t_0^8)^2\}\le Z^{2/17+o(1)}$, splitting at $t_0=Z^{2/17}$. Sum over dyadic $t_0$.
\end{proof}

\subsection{Exhaustion}
We work under \eqref{eq:range}. First a square-divisibility estimate: if $m=8$ and $s^2\mid Q_c(r)$ for vertices $r,s$ with $w_r\ge2$, then $H=Q_c(r)/s^2\ll(r/t)^2\le W/t^8<t^{1/2}\le Z^{1/16}$, and for fixed $H$ the equation $(2r+c)^2-4Hs^2=c^2-4$ has $Z^{o(1)}$ solutions by Lemma~\ref{lem:norm}; since $1/16<2/17$ this case is counted. Also for $m=8$ a linear factor $r+1$ is not divisible by $s^2$, since $r/t\le W/t^8<t^{1/2}$.

\emph{Exponents at least four.} Suppose $a\ge4$ occurs at $p$, with $x_C=p^aU$, $y_C=p^bV$, $a>b$. By \eqref{eq:sourcediv}, $p^{a-b}\mid\sigma(V)$, since $p\nmid F_b(p)$. As $\sigma(V)\le2^8V$, $W\ge2^{-8}p^{2a}U$, and \eqref{eq:range} forces $a=4$, $U=1$. A shared prime exists, so $b\ge1$, and every prime of $V$ is negative and unshared, so
\begin{equation}\label{eq:largeexp}
V\mid F_4(p),\qquad p^{4-b}\mid\sigma(V).
\end{equation}
For $m=8$: if a linear factor $q+1$ of some $F_e(q)$ with $q^e\parallel V$ supplies $p$, there is a two-cycle with one nonlinear edge (Lemma~\ref{lem:onenonlinear}(a)). Otherwise $V$ has total multiplicity $4-b\le3$, at most one prime of $V$ has exponent at least two, and it supplies all of $p^{4-b}$ from a quadratic factor, so $4-b\ge2$ and the square estimate applies. For $m\le7$, $V$ is nonempty of multiplicity at most $3-b$. If $V=q$ then $b\le2$, $p^2\mid q+1$, $q\ge2p^2-1$, and $F_4(p)/q$ is a positive integer congruent to $-(1+p)$ modulo $p^2$ but less than $p^2-p-1$, impossible (compare \cite[Lemma~11]{bvz}). If $V=qr$ then $b=1$, and neither $q+1$ nor $r+1$ is divisible by $p^2$ by the same argument, contradicting $p^3\mid(q+1)(r+1)$. If $V=q^2$ then $b=1$; with $H=F_4(p)/q^2$ and $K=Q_1(q)/p^3$,
\[
HK=p+1+\frac{p^2+p+1+H(q+1)}{p^3},
\]
and $q\gg p^{3/2}$ gives $H(q+1)\ll p^{5/2}$, so the fraction lies strictly between $0$ and $1$, impossible.

\emph{Exponents at most three.} Call a vertex heavy if its larger exponent is at least $2$. Shared vertices are heavy of weight at least $3$, other heavy vertices have weight at least $2$, other vertices weight $1$; there are at most three heavy vertices, and quadratic edges come from heavy vertices. An edge changes sign when it comes from the larger exponent of its sender and preserves sign when it comes from the smaller positive exponent, so only shared vertices send sign-preserving edges. With three heavy vertices every shared vertex has smaller exponent $1$. Two-cycles were treated in Lemma~\ref{lem:twoquad}; assume none. A shortest cycle has no chords, so when it exhausts the source, \eqref{eq:sourcediv} requires each vertex to receive its whole exponent difference from its predecessor. For $F_3(r)=(r+1)(r^2+1)$ an odd prime divides at most one factor.

\emph{Case $m=8$.} Cycles with one or two quadratic edges are counted by Lemmas~\ref{lem:onenonlinear}(a) and~\ref{lem:twoquad}. A shortest cycle with three quadratic edges needs three heavy vertices and leaves room for at most one more vertex; a triangle of quadratic edges would change sign three times, so it is a four-cycle exhausting the source with weights $3,2,2,1$. At a weight-$2$ vertex an unshared square comes from one incoming edge: a linear label is too small and a quadratic one falls under the square estimate.

\emph{Case $m=7$.} A cycle with one quadratic edge is counted by Lemma~\ref{lem:onenonlinear}(b). A shortest cycle with at least two quadratic edges has at most four vertices. A triangle needs a sign-preserving edge; with three quadratic edges all would change sign, and if one of two quadratic edges preserved sign its sender would have exponents $3,2$, leaving too little weight. So the linear edge preserves sign, its sender is shared, the other two vertices are heavy, and the weights are $3,2,2$; a weight-$2$ vertex then receives its square from $p+1$ for the weight-$3$ vertex $p$, so $p+1\ge t^2$ and $W\ge p^3t^4\gg t^{10}$, contrary to \eqref{eq:range}. A four-cycle exhausts the source with a shared vertex $p$ of weight $3$, an unshared square $q^2$ and two vertices of weight $1$. If $q^2\mid Q_1(p)$, put $H=Q_1(p)/q^2\ll(p/t)^2$; Lemma~\ref{lem:norm} gives $Z^{o(1)}$ choices per $H$, and $W\gg t^7H^{3/2}$ makes $\min(t,H)=O(Z^{2/17})$. Otherwise $q^2\mid r+1$ for a weight-$1$ vertex $r$, whose predecessor is $p$ (the other weight-$1$ vertex $s$ would give $s>r\ge q^2-1$ and $W\gg t^9$), so $r\mid Q_1(p)$. With $k=(r+1)/q^2$ and $h=Q_1(p)/r$ we get $hk\ll(p/t)^2$ and $W\gg t^8(p/t)^3$, so $hk\ll t^{1/3}\le Z^{1/21}$, and for fixed $h,k$ the equation $(2p+1)^2-4hkq^2=-3-4h$ has $Z^{o(1)}$ solutions.

\emph{Case $m\le6$.} A cycle of length at least three needs a shared vertex, so the source has at most four vertices. A four-cycle has weights $3,1,1,1$ with the shared vertex sending the only quadratic edge, and Lemma~\ref{lem:onenonlinear}(c) applies. A triangle needs a sign-preserving edge. With one heavy vertex, it is shared with smaller exponent $1$ and must send a quadratic edge, which changes sign like the other two edges, impossible. Otherwise the weights are $3,2,1$: a shared $p$ with exponents $2,1$, an unshared square $q^2$ and a prime $r$, the sign-preserving edge coming from $p+1$. The orientation $p\to q\to r\to p$ gives $q^2\mid p+1$, $r\mid Q_1(q)$, $p\mid r+1$, so $p\ge2q^2-1$ and $r\ge2p-1>Q_1(q)$; the orientation $p\to r\to q\to p$ gives $r\mid p+1$, $q^2\mid r+1$, $p\mid Q_1(q)$, so $r\ge2q^2-1$ and $p\ge2r-1>Q_1(q)$. Both are impossible for large $q$.

The number of patterns for $m\le8$ is bounded, and every case gives $Z^{2/17+o(1)}$ minima or fewer. This proves Proposition~\ref{prop:local}, and Theorem~\ref{thm:primitive}.

\section{Counting all solutions}\label{sec:all}

Put $\alpha=4/17$. Theorem~\ref{thm:primitive} counts ordered cores $(u,v)$ with both entries at most $Z$ by $O_\varepsilon(Z^{\alpha+\varepsilon})$; by the partner bound in its proof, the same holds with only $u\le Z$. For an integer $m$ let $\rad(m)$ be the product of its prime factors, and define
\[
g(j)=\sum_{(u,v)\text{ core}}\ \sum_{\substack{l\mid\rad(uv)\\ ul=j}}\mu(l).
\]
The inner sums are finite. By Lemma~\ref{lem:core}, $f(n)$ counts the pairs $(\text{core }(u,v),\,t)$ with $ut=n$ and $\gcd(t,uv)=1$; expanding the coprimality condition by M\"obius inversion over $l\mid\rad(uv)$ gives
\begin{equation}\label{eq:fg}
f(n)=\sum_{j\mid n}g(j),\qquad\sum_{j\le X}|g(j)|\ll_\varepsilon X^{\alpha+\varepsilon}.
\end{equation}
For the bound, each core with $u\le X$ contributes at most $2^{\omega(uv)}\ll_\eta(uv)^\eta$ terms, and $uv\le X^{2+o(1)}$.

\begin{proof}[Proof of Theorem~\ref{thm:count}]
\emph{The asymptotic.} By \eqref{eq:fg} and dyadic grouping, $\sum_{j>X}|g(j)|/j\ll X^{\alpha+\varepsilon-1}$, so
\[
\kappa=\sum_{j\ge1}\frac{g(j)}j=\sum_{(u,v)\text{ core}}\frac1u\prod_{p\mid uv}\Bigl(1-\frac1p\Bigr)
\]
converges absolutely; each term is positive and the core $(12,14)$ contributes, so $\kappa>0$. Summing \eqref{eq:fg}, $C(X)=\sum_{j\le X}g(j)\lfloor X/j\rfloor=\kappa X+O(X^{\alpha+\varepsilon})$.

\emph{Finitely many primitive solutions.} By Proposition~\ref{prop:ess} there are finitely many cores, so $g$ has finite support, $f$ is periodic with period the least common multiple of that support, $\kappa$ is rational, $C(X)-\kappa X$ is bounded, and $\sum f(n)z^n$ is a rational function.

\emph{Infinitely many.} First, $g$ has infinite support. By Proposition~\ref{prop:ess} the cores are not supported on a finite set, so infinitely many primes $P$ occur, with different exponents, in some solution. For such $P$ choose a solution with this property minimising the common value of $A$, and write its side with the larger $P$-exponent as $n=P^ea$ with $P\nmid a$. Every partner of $a$ is coprime to $P$, by minimality, so multiplying by $P^e$ gives distinct partners of $n$; the other side of the chosen solution is one more, as its $P$-exponent is smaller. So $f(n)>f(a)$, and by \eqref{eq:fg} some $j\mid n$ with $P\mid j$ has $g(j)\ne0$.

For $q\ge1$ put $B(q)=\sum_{m\ge1}g(qm)/m$, absolutely convergent by \eqref{eq:fg}. In the language of Ramanujan expansions, $g$ is the Eratosthenes transform of $f$, $B(q)/q$ is the $q$-th Wintner coefficient of $f$, and \eqref{eq:mobiusB} and \eqref{eq:twist} below are the classical inversion and mean-value formulas \cite[Definition~3, Proposition~2]{coppola}, \cite{ss}; we include the short proofs for the case at hand. Then
\begin{equation}\label{eq:mobiusB}
g(q)=\sum_{m\ge1}\frac{\mu(m)}mB(qm),
\end{equation}
the rearrangement being justified by $\sum_r|g(qr)|\tau(r)/r<\infty$, where $\tau(r)\ll_\eta r^\eta$. If $\sum_q|B(q)|^2$ converged, Cauchy--Schwarz in \eqref{eq:mobiusB} would give $|g(q)|\le(\sum m^{-2})^{1/2}(\sum_{j\ge q}|B(j)|^2)^{1/2}\to0$, and integer values would force finite support. So $\sum_q|B(q)|^2=\infty$.

If $\xi$ is a root of unity of exact order $q\ge2$, then
\begin{equation}\label{eq:twist}
\lim_{X\to\infty}\frac1X\sum_{n\le X}f(n)\xi^n=\frac{B(q)}q,
\end{equation}
because for each $j$ in \eqref{eq:fg} the mean of $\xi^n$ over multiples $n$ of $j$ is $1/j$ if $q\mid j$ and tends to $0$ otherwise, and the tail is controlled by $\sum_{j>J}|g(j)|/j$. Put $D(n)=C(n)-\kappa n$. Its first difference is $f(n)-\kappa$, so by partial summation and $D(X)=o(X)$,
\[
\lim_{X\to\infty}\frac1X\sum_{n\le X}D(n)\xi^n=\frac{B(q)}{q(1-\xi)}=:b_\xi .
\]
For $\xi_q=e^{2\pi i/q}$, $2\le q\le Q$, the mean square of $D(n)-\sum_qb_{\xi_q}\overline{\xi_q}^{\,n}$ is nonnegative and the cross terms between distinct frequencies have mean zero, so
\[
\liminf_{X\to\infty}\frac1X\sum_{n\le X}D(n)^2\ge\sum_{q=2}^Q|b_{\xi_q}|^2\ge\frac1{4\pi^2}\sum_{q=2}^Q|B(q)|^2,
\]
using $|1-\xi_q|\le2\pi/q$. Letting $Q\to\infty$ gives the mean-square statement.

Finally, $F(z)=\sum f(n)z^n$ converges in the unit disc, and \eqref{eq:twist} gives $\lim_{t\uparrow1}(1-t)F(t\xi)=B(q)/q$. So every root of unity of an order $q$ with $B(q)\ne0$ is a singularity. There are infinitely many such $q$, since $\sum|B(q)|^2=\infty$. For $0<a<b<1$ the number of $k\in(aq,bq]$ coprime to $q$ is $(b-a)\varphi(q)+O(2^{\omega(q)})$, positive for large $q$, so these singularities are dense in the circle, which is therefore a natural boundary.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:guy}]
By Lemma~\ref{lem:core}, the solutions $(m,n)$ with $m<n$ correspond bijectively to pairs (core $(u,v)$ with $u<v$, integer $t\ge1$ with $\gcd(t,uv)=1$), via $(m,n)=(ut,vt)$. For a core with $v\le X$, the number of $t\le X/v$ coprime to $uv$ is $(X/v)\prod_{p\mid uv}(1-1/p)+O(2^{\omega(uv)})$. By Theorem~\ref{thm:primitive} there are $O_\varepsilon(Y^{\alpha+\varepsilon})$ cores with $v\le Y$, so dyadic grouping gives $\sum_{v>X}1/v\ll X^{\alpha+\varepsilon-1}$, which bounds the tail of $\kappa'$, and $\sum_{v\le X}2^{\omega(uv)}\ll X^{\alpha+2\varepsilon}$, as $uv\le X^2$. The core $(12,14)$ gives $\kappa'>0$.
\end{proof}

\begin{corollary}\label{cor:density}
The set of positive integers that belong to some solution has a natural density, and the density is positive.
\end{corollary}

\begin{proof}
The set is the union over cores $(u,v)$ of the sets $S_{u,v}=\{ut,vt:t\ge1,\ \gcd(t,uv)=1\}$, and membership of $n$ in $S_{u,v}$ depends only on $n$ modulo $uv\rad(uv)$. So the union over cores with $\max(u,v)\le V$ is periodic and has a density $\delta_V$, increasing in $V$. By Lemma~\ref{lem:ratio} both entries of a core are at most $\min(u,v)^{1+o(1)}$, so Theorem~\ref{thm:primitive} gives $O_\varepsilon(Y^{\alpha+\varepsilon})$ cores with $\min(u,v)\le Y$, and $\sum1/\min(u,v)$ over cores converges. The cores with $\max(u,v)>V$ contribute a set of upper density at most $2\sum_{\max(u,v)>V}1/\min(u,v)$, which tends to $0$. So the density exists and equals $\lim_V\delta_V\ge\delta_{14}>0$.
\end{proof}

\section{Solutions on few primes}\label{sec:small}

In this section $(x,y)$ is any solution; primitivity is not assumed. Put $G=\gcd(x,y)$, $L=\operatorname{lcm}(x,y)$, $x=Gm$, $y=Gn$, so $\gcd(m,n)=1$ and $L=Gmn$. For a prime $p$ let $l_p=v_p(G)$ and $h_p=v_p(L)$, so $p\mid mn$ exactly when $l_p<h_p$. For such $p$ put
\[
\theta_p=\frac{1-p^{-h_p-1}}{1-p^{-l_p-1}},\qquad\text{so that}\qquad 1<\theta_p<1+\frac1{p^{l_p+1}-1}\le\frac p{p-1},
\]
and $I(L)/I(G)=\prod_{p\mid mn}\theta_p$, since $I(p^e)=(1-p^{-e-1})/(1-p^{-1})$.

\begin{lemma}\label{lem:k}
$k=\sigma(x)/n=\sigma(y)/m$ is an integer, $\sigma(x)\sigma(y)=\sigma(G)\sigma(L)$, $(k/\sigma(G))^2=I(L)/I(G)$, and $k\ge\sigma(G)+1$.
\end{lemma}

\begin{proof}
From $Gm\sigma(x)=Gn\sigma(y)$ and $\gcd(m,n)=1$ we get $n\mid\sigma(x)$, and $\sigma(y)=km$. At each prime the exponents of $x,y$ are those of $G,L$ in some order, which gives the product identity. Then $k^2mn=\sigma(G)\sigma(L)$ and $mn=L/G$ give the square identity. Since $mn>1$, $I(L)/I(G)>1$, so $k>\sigma(G)$.
\end{proof}

For $p\mid mn$ let $g_p=\gcd(l_p+1,h_p+1)$, $D_p=(p^{l_p+1}-1)/(p^{g_p}-1)$ and $E_p=(p^{h_p+1}-1)/(p^{g_p}-1)$. Since $\gcd(p^a-1,p^b-1)=p^{\gcd(a,b)}-1$, these are coprime integers, both prime to $p$, and $D_p\le p^{l_p+1}-1$. Also
\begin{equation}\label{eq:Aquot}
\frac{A(p^{h_p})}{A(p^{l_p})}=p^{h_p-l_p}\frac{E_p}{D_p},\qquad\frac{E_p}{D_p}=p^{h_p-l_p}\theta_p .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Suppose $x=p^aq^b\ne y=p^cq^d$ with $A(x)=A(y)$ (if only one prime occurs, take any other prime with exponents zero). Since $A(p^e)$ increases with $e$, the exponent differences have opposite signs; say $a<c$ and $b>d$, so $m=q^{b-d}$ and $n=p^{c-a}$. By \eqref{eq:Aquot}, $A(x)=A(y)$ reads $q^{b-d}E_q/D_q=p^{c-a}E_p/D_p$, both sides in lowest terms. Hence $D_q=D_p=:D$ and $q^{b-d}E_q=p^{c-a}E_p$, so $W=E_q/p^{c-a}=E_p/q^{b-d}$ is an integer with
\[
W^2=\frac{E_qE_p}{q^{b-d}p^{c-a}}=D^2\theta_q\theta_p>D^2 .
\]
So $W\ge D+1$ and $\theta_q\theta_p\ge(1+1/D)^2$. But $D=D_q\le q^{d+1}-1$ and $D=D_p\le p^{a+1}-1$, so $\theta_q<1+1/D$ and $\theta_p<1+1/D$, a contradiction.
\end{proof}

\begin{theorem}\label{thm:three}
Let $(x,y)$ be a solution with $\omega(xy)=3$. After exchanging $x$ and $y$ if necessary:
\begin{enumerate}
\item every prime of $xy$ has different exponents in $x$ and $y$, and $m=p^aq^b$, $n=s^c$ with $a,b,c\ge1$;
\item $\sigma(G)+1\le k<\tfrac{\sqrt{15}}2\sigma(G)$, so $\sigma(G)\nmid k$;
\item $\sigma(s^{l_s})\mid k$, and the largest divisor of $\sigma(p^{l_p})\sigma(q^{l_q})$ coprime to $pq$ divides $k$;
\item $p$ or $q$ divides $G$; in particular $G\ne1$;
\item if $G$ is a power of $p$ then $q\mid\sigma(p^{l_p})$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) An equal exponent $e\ge1$ at a prime $P$ would give the solution $(x/P^e,y/P^e)$ on two primes, against Theorem~\ref{thm:two}. If all three primes had the larger exponent on one side, monotonicity of $A(P^e)$ would make that side's value larger. (ii) The lower bound is Lemma~\ref{lem:k}. For the upper, $(k/\sigma(G))^2=\prod\theta_P<\prod P/(P-1)\le2\cdot\frac32\cdot\frac54=\frac{15}4$. (iii) We have $\sigma(p^{h_p})\sigma(q^{h_q})\sigma(s^{l_s})=\sigma(x)=ks^c$ and $\sigma(p^{l_p})\sigma(q^{l_q})\sigma(s^{h_s})=\sigma(y)=kp^aq^b$; $\sigma(s^{l_s})$ is prime to $s$ and the stated divisor is prime to $pq$. (iv) If $l_p=l_q=0$ then $\sigma(G)=\sigma(s^{l_s})$ divides $k$ by (iii), against (ii). (v) If $G=p^{l_p}$ and $q\nmid\sigma(p^{l_p})$, then $\sigma(G)=\sigma(p^{l_p})$ is prime to $pq$, so it divides $k$ by (iii), against (ii).
\end{proof}

\begin{corollary}\label{cor:primepower}
If $s$ is prime and $(s^d,x)$ is a solution, then $x$ has at least three prime factors other than $s$.
\end{corollary}

\begin{proof}
Fewer than two are excluded by Theorem~\ref{thm:two}. With exactly two, $p$ and $q$, the side $x$ has the larger exponents at $p,q$, so $s$ has its larger exponent in $s^d$ and $G$ is a power of $s$, against (iv).
\end{proof}

\begin{proposition}\label{prop:L1}
Let $p,r,s$ be primes with $r,s\ne p$, and $a>b\ge0$. Then $A(p^ar)=A(p^bs)$ if and only if $p=2$, $r=2^{b+1}-1$ and $s=2^{a+1}-1$.
\end{proposition}

\begin{proof}
Put $h=p^{a-b}$ and $L=p^{b+1}$. The equation reads $s(s+1)=h\frac{hL-1}{L-1}r(r+1)$, which exceeds $h^2r(r+1)$, so $s>hr$ and $s>r+1$. Thus $s$ divides $(hL-1)/(p-1)$, so $hr<s<hL$ and $r\le L-1$. Clearing denominators, $h$ is coprime to $s(L-1)$, so $h\mid s+1$; write $s=hk-1$ with $k\ge r+1$. Then
\[
k(hk-1)-hr(r+1)=\frac{(h-1)r(r+1)}{L-1}\le(h-1)(r+1).
\]
The left side increases with $k$ and equals the right side at $k=r+1$, so $k=r+1$, $r=L-1$ and $s=hL-1$. Since $s\mid(hL-1)/(p-1)$ and $s=hL-1$, $p=2$. The converse is a direct computation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mersenne}]
Write $P=p^\alpha$, $L=p^u$, $S=s^\gamma$, $E=\sigma(S)$, $w=p^{\gcd(u,\alpha)}$, and
\[
D=\frac{L-1}{w-1},\qquad F=\frac{LP-1}{w-1}=PD+f,\qquad f=\frac{P-1}{w-1}.
\]
Then $\gcd(D,F)=1$ and $p\nmid D$. Dividing the equation by $p^{u-1}$ and by $(w-1)/(p-1)$ gives
\begin{equation}\label{eq:thmI}
Pq(q+1)F=SED .
\end{equation}
So $P\mid E$ and $D\mid q(q+1)$. Put $K=E/P$; then $K^2=q(q+1)\frac F{PD}\frac ES$.

First, $q\mid D$. Otherwise $q\mid K$ by \eqref{eq:thmI}, and $(K/q)^2=\frac{q+1}q\frac F{PD}\frac ES$ has three factors in $(1,\frac t{t-1})$ for $t=q,p,s$, so $1<K/q<2$, impossible. Write $D=qC$ with $C\mid q+1$. Then $(q+1)F=SKC$, $1<F/(PD)=1+f/(PD)<1+1/q$ (as $f<P$ and $D\ge q$), and $K^2>q(q+1)$ gives $K\ge q+1$.

\emph{The case $K=q+1$.} Then $F=SC$, so $C=1$ (as $\gcd(D,F)=1$), and $S=Pq+f$, $E=P(q+1)$, and $s(E-S)=E-1$ gives $s(P-f)=P(q+1)-1$, so $s>q+1$. If $w=2$ then $E-S=1$, so $\gamma=1$, and Proposition~\ref{prop:L1} with $a=u-1+\alpha$, $b=u-1$ gives the conclusion. If $w\ge3$ then $f\equiv1\pmod w$ and $w\mid P$, so $s\equiv1\pmod w$, and $4\mid s-1$ if $p=2$. The lifting-the-exponent lemma then gives $v_p(E)=v_p(\gamma+1)$, so $P\le\gamma+1$. For $\gamma=1$ this contradicts $P\ge w\ge3$. For $\gamma\ge2$, $s^{\gamma-1}\ge\gamma+1\ge P$ gives $sP\le S<E=P(q+1)$, so $s\le q$, against $s>q+1$.

\emph{The case $K\ge q+2$.} If $s>q$ then $E/S<1+1/q$ and $K^2<(q+1)^3/q<(q+2)^2$, impossible. If $\gamma=1$ then $s+1=E=PK\ge2(q+2)$, so $s>q$, impossible. It remains to exclude $\gamma=2$, $s<q$. Here $P^2q(q+1)<SE=s^2(s^2+s+1)$ and $q\ge s+1$ give $P<s$. Put $V=2Pq+P$ and $M=2s^2+s$. From $(q+1)F=SKC$, $F=PqC+f$ and $K=E/P$ we get $P^2q(q+1)+P(q+1)f/C=SE$, and $4SE=M^2+3s^2$, so
\[
V^2-M^2=3s^2+P^2-\frac{4P(q+1)f}C .
\]
As $P<s$, $V^2<M^2+4s^2<(M+1)^2$, so $V\le M$. Also $SE<P^2(q+1)^2$ (from $F/(PD)<1+1/q$), so $4SE<(V+P)^2$ and $V+P>M$. Thus $0<V+P-M\le P<s$; since $V+P=2P(q+1)$ and $s\mid M$, this gives $s\nmid q+1$, hence $S\mid F$. Now $CK/(q+1)=F/S$ is an integer greater than $C$, so
\[
\Bigl(1+\frac1C\Bigr)^2\le\Bigl(\frac K{q+1}\Bigr)^2<\frac ES=1+\frac1s+\frac1{s^2},
\]
giving $C>2s^2/(s+1)$, so $C\ge2s-1$. With $P(q+1)=(V+P)/2<s^2+s$ and $f\le P-1\le s-2$,
\[
\frac{4P(q+1)f}C<\frac{4(s^2+s)(s-2)}{2s-1}<3s^2,
\]
so $V^2-M^2>P^2>0$, against $V\le M$.
\end{proof}

\begin{remark}
In the setting $x=p^{u-1+\alpha}q^{m-1+b}s^c$, $y=p^{u-1}q^{m-1}s^{c+\gamma}$ of Theorem~\ref{thm:three} with a general gcd, we have further restrictions: $c+1<4\gamma$ always, $c+1<2\gamma$ when $m\mid b$ or $u\mid\alpha$, and a Mersenne classification under explicit divisibility conditions. These are formalised in Lean (Section~\ref{sec:lean}) but not reproduced here. The conjecture that every solution on three primes is a Mersenne pair remains open.
\end{remark}

\section{Computations}\label{sec:comp}

Two programs that share no code, one in Python and one in PARI/GP, find $38$ primitive solutions with $x<y\le10^6$ and $46$ with $y\le1{,}500{,}000$; each groups $n$ by $A(n)$ and tests the common divisors $d>1$ of each colliding pair, stopping at the first that leaves a solution. Both programs check that the largest ratio among the $46$ is $189875/119700\approx1.5863$.

A primitive solution with a larger ratio is
\[
\begin{aligned}
x&=2^{21}3^55^47\,11^213^217^719^223^629^431\,37^241^443^247^253^361^379^2\\
&\quad\cdot97\cdot113\cdot131\cdot157\cdot349\cdot523\cdot547\cdot1723\cdot5581\cdot7793\cdot889453\cdot25646167\cdot88009573,\\
y&=17^623^529^637\,41^543^353^461^571\cdot79\cdot89\cdot127\cdot137\cdot229\cdot281\cdot431\cdot433\cdot631\cdot683\\
&\quad\cdot1861\cdot2791\cdot10847\cdot13999\cdot41761\cdot579281\cdot732541\cdot830279\cdot5336717,
\end{aligned}
\]
with $y/x=2.36236661403\ldots$. The same two programs confirm $A(x)=A(y)$, that the listed factors are prime, that $\gcd(x,y)$ has $201{,}600$ divisors, and that none of the $201{,}599$ common divisors $d>1$ leaves a solution $(x/d,y/d)$. By Lemma~\ref{lem:ratio}, any solution with ratio $R$ has $\omega(x)>2\log_2R$.

\section{Formal verification}\label{sec:lean}

Most results of Section~\ref{sec:small} are formalised in Lean~4 with Mathlib, with no \texttt{sorry} and only the standard axioms. The Lean files cover Lemma~\ref{lem:ratio} (in the form $y^2\le2^{\omega(x)}x^2$), Lemma~\ref{lem:k}, Theorem~\ref{thm:two}, Theorem~\ref{thm:three}(i) in the form that every prime dividing $xy$ has different exponents in $x$ and $y$ and the larger exponents are not all on one side, (iii) first part, (iv), and the weaker bound $k<2\sigma(G)$ in place of (ii), Corollary~\ref{cor:primepower}, Proposition~\ref{prop:L1} with the Mersenne family and its primitivity, Theorem~\ref{thm:mersenne}, and the further three-prime restrictions mentioned at the end of Section~\ref{sec:small}. The lifting-the-exponent step uses Mathlib's \texttt{Nat.multiplicity\_pow\_sub\_pow}. The explicit split $m=p^aq^b$, $n=s^c$ of (i) follows from these, and the sharp constant in (ii), the second part of (iii) and part (v) are not formalised. The statements were also mutation-tested: $47$ variants of named statements, each intended to be false, were substituted one at a time, and each made the Lean files fail to compile. A compilation failure does not by itself show that a variant is false, and not every named result has a variant; the release lists the coverage. Sections~\ref{sec:count} and \ref{sec:all} and Proposition~\ref{prop:ess} are not formalised.

Code and the Lean formalisation are in the folder \texttt{n-times-sigma} of \url{https://github.com/jvvk/mathematics} (tag \texttt{n-times-sigma-v1}), archived on Zenodo as \doi{10.5281/zenodo.25631427}. Prepared with AI assistance.

\end{document}